\documentclass[11pt]{amsart}
\usepackage[hmargin=1.04in,vmargin=0.97in]{geometry}
\ifdefined\pdftexversion\usepackage{cmap}\fi
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,lmodern,booktabs,microtype,xcolor,xurl,tikz}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={EINSTEIN’S BINDING-ENERGY TABLE AND COLLAPSE OF COLLISIONLESS MATTER},pdfauthor={C. M. Hong}}
\newtheorem{thm}{Theorem}
\newtheorem{prop}{Proposition}
\newtheorem{cor}{Corollary}
\theoremstyle{remark}
\newtheorem{rem}{Remark}
\allowdisplaybreaks[2]
\definecolor{ink}{gray}{0.08}
\definecolor{sea}{gray}{0.21}
\definecolor{rust}{gray}{0.48}
\definecolor{muted}{gray}{0.25}
\newcommand{\M}{\mathcal M}
\newcommand{\R}{R_0}

\newcommand{\st}{s_{\rm c}}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi: #1}}

\title[Einstein's binding-energy table and collisionless collapse]{EINSTEIN'S BINDING-ENERGY TABLE AND\\COLLAPSE OF COLLISIONLESS MATTER}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{27 December 2026}
\thanks{Paper and Lean archive at \url{https://doi.org/10.5281/zenodo.25694080}}
\begin{document}
\begin{abstract}
We disprove three entries in Einstein's 1939 binding-energy table. Even allowing for rounding, each exceeds the maximum of his own formula. We characterize the unique maximum exactly and prove in Lean~4 that both its position and its value are transcendental ($s_*=0.144292282264\ldots$, $E(s_*)=0.040894871355\ldots$). The corrected peak and Einstein's estimate of $0.15$ lie on opposite sides of the exact threshold $1-2\sqrt{22}/11$ for a coherent shell to reach its Schwarzschild radius from near equilibrium. At the peak, this inward path is blocked. For particles moving independently, we prove a trapping criterion for the spherically symmetric Einstein--Vlasov system that allows repeated crossings. We use it to construct smooth clouds just outside $2M$ that form trapped spheres and whose angular momentum distributions approach that of the peak shell.
\end{abstract}
\maketitle
\enlargethispage{2pt}

\section{Introduction}
In 1939 Einstein studied a spherical cluster of particles on circular orbits and argued that such a cluster cannot be compressed to its Schwarzschild radius \cite{E39}. A table on p.~930 of his paper lists the binding energy of a shell of such orbits. Three of its five entries exceed the largest value that the formula above the table can produce. Einstein correctly identified an interior maximum and estimated its location quite closely. This paper corrects the table, asks what the corrected peak implies for collapse, and answers first for a coherent shell and then for a smooth collisionless gas.

Take $G=c=1$. Let $M$ be the exterior mass, $r_0$ the isotropic equilibrium radius and $\R$ its areal radius. In Einstein's notation $M=\mu$ and $s=\sigma$. Put
\begin{equation}\label{params}
  s=\frac M{2r_0},\qquad q=\frac M{\R}=\frac{2s}{(1+s)^2},\qquad
  b=\sqrt{1-2q}=\frac{1-s}{1+s},\qquad 0<s<2-\sqrt3 .
\end{equation}

\noindent\textbf{The coherent shell.} The binding energy peaks at $s_*=0.14429228\ldots$. At fixed mass and angular distribution, a coherent shell admits an inward branch from arbitrarily near equilibrium to $2M$ exactly when $s\ge\st=1-2\sqrt{22}/11$ (Theorem~\ref{shell}). The peak lies below this threshold and Einstein's round figure $0.15$ lies above it.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\fill[sea!9] (0,0) rectangle (9.21,.76);
\fill[rust!10] (9.21,0) rectangle (12.8,.76);
\node[sea] at (4.6,.38) {Coherent inward path blocked};
\node[rust] at (11.0,.38) {Path allowed};
\draw[ink] (0,0)--(12.8,0);
\foreach \p/\lab in {0/0.14,5.494/0.14429228,9.21/0.14719713,12.8/0.15}{
 \draw[ink] (\p,.09)--(\p,-.12);
 \node[below] at (\p,-.13) {$\lab$};}
\node[above,sea] at (5.494,.76) {Binding peak $s_*$};
\node[above,rust] at (9.21,.76) {Threshold $\st$};
\fill[sea] (5.494,0) circle (2.1pt);
\draw[rust,thick] (9.21,-.06)--(9.21,.76);
\end{tikzpicture}
\end{center}
{\small\color{muted}Figure 1. Each point on the axis is a different equilibrium. At equality the coherent branch exists. The energy and particle distribution of each equilibrium are fixed when its motion is tested.\par}

\medskip
\noindent\textbf{The gas.} A real cluster need not move coherently. We therefore treat massive collisionless matter with a smooth phase-space density. On an ingoing null cone $v=0$ let $m(r)$ be the enclosed mass and let $B(r)$ be the null metric coefficient, normalized to one at infinity. It is positive and nondecreasing, and it decreases inward through matter with large outgoing momentum. For a radius $R$ write
\[
 G_0=R-2m(R),\qquad q_R=\frac1{B(R)},\qquad b_d=\frac1{B(3R/4)} .
\]
Theorem~\ref{trap} states that a trapped sphere forms by advanced time $R/6$ whenever
\begin{equation}\label{intro}
 \frac{G_0}{R}<\frac{c\,q_R}{b_d}\exp\left(-\frac{b_d-q_R}{c}\right),\qquad
 c=\frac1{20}\left[1-\left(\frac9{11}\right)^{15/2}\right]=0.03889947\ldots .
\end{equation}
Beyond the enclosed mass, the test uses the momenta only through $B$. The theorem places no bound on the largest momentum or on the number or direction of crossings, and $B$ may tend to zero along a sequence of data.

\medskip
\noindent\textbf{Einstein's distribution as a gas.} The two parts meet in Section~\ref{einsteingas}. Give a gas the angular-momentum distribution of the peak equilibrium. Inside the interval forbidden to the coherent shell there is an extremely thin layer that such a gas can never occupy as a whole (Corollary~\ref{spread}). Just outside $2M$ arbitrarily thin layers are possible, and every sufficiently thin cloud of this kind with bounded normalized momentum forms a trapped sphere (Theorem~\ref{ceiling} and Corollary~\ref{peakgas}). The motion from equilibrium to the neighborhood of $2M$ remains an open problem.

\medskip
\noindent\textbf{Mass alone does not decide.} Section~\ref{secpair} gives pairs of clouds with identical enclosed mass at every radius and opposite futures. Their maximum compactness can approach zero or one.

\medskip
\noindent\textbf{Earlier work.} Gleiser and Ramirez \cite{GR09} derived the shell equation and the limiting angular distribution used here. Oppenheimer and Snyder \cite{OS39} and Raychaudhuri \cite{Ray53} studied the role of radial collapse and the limitations of stationary models. For the Einstein--Vlasov system, sufficient conditions for collapse in spherical symmetry are due to Andr\'easson, Kunze and Rein \cite{AKR11}, and Andr\'easson and Rein proved trapped-surface formation in the advanced null coordinates that we use \cite{AR10}. Their data contain a central steady state and satisfy a restriction on angular momentum tied to its mass. Later results treat complete regular pasts \cite{A12}, approximations to dust \cite{AR25} and data at rest near maximum compactness \cite{SB26}. Without symmetry, Athanasiou, Mondal and Yau \cite{AMY} treat massless particles. For a scalar field, Christodoulou \cite{C91} proved that for sufficiently small outgoing-cone thickness $\delta$, a trapped sphere forms once the normalized mass input $\eta$ exceeds a quantity of order $\delta\log(1/\delta)$ (see the restatement in \cite[Theorem~1.1]{AL20}). Test \eqref{intro} differs in its matter model, its cone and its data, and its dependence on $b_d$ is exponential. We do not know whether the exponential is necessary. Section~\ref{discussion} compares the remaining results.

\section{The numerical error on Einstein's page 930}\label{table}
\noindent\textbf{The row at $\sigma=0.14$.} Einstein gives a formula for $\Sigma$ and then tabulates $E=(\Sigma-\sigma)/\sigma$. In his notation, with $F(z)=z-\arctan z$, the formula reads
\[
 z_{r_0}=\sqrt2\,\frac{\sqrt{1-4\sigma+\sigma^2}}{1+\sigma},\qquad
 \Sigma=\frac{(1+\sigma)^2}{\sqrt8}\left[F(\sqrt2)-F(z_{r_0})\right].
\]
Substitution gives $z_{r_0}=0.8410080571\ldots$ and $\Sigma=0.1457185942\ldots$. Hence
\[
 \frac{0.1457185942\ldots-0.14}{0.14}=0.0408471016\ldots,\qquad\text{where the table prints }0.06 .
\]
Einstein prints no intermediate arithmetic, so the source of the discrepancy, in calculation or in typesetting, cannot be identified.

\medskip
\noindent\textbf{The maximum.} Let $\M$ be the sum of the particle rest masses. Then $E=\M/M-1$. Put $y=\sqrt{1-3q}=\sqrt{1-4s+s^2}/(1+s)$. Substitution gives
\begin{equation}\label{Aq}
 1+E=\frac{F(\sqrt2)-F(\sqrt2\,y)}{\sqrt2\,q}
       =\frac1q\int_0^q f(u)\dd u,\qquad
 f(u)=\frac{\sqrt{1-3u}}{1-2u}.
\end{equation}
The integral form follows by differentiating $q(1+E)$, which vanishes at $q=0$. The binding energy as a fraction of rest mass is $E/(1+E)$ and has the same maximizer.

\begin{prop}\label{peak}
Let $q_*$ be the unique root in $(1/6,1/3)$ of
\begin{equation*}
 h(q)=qf(q)-N(q)=0,\qquad N(q)=\int_0^q f(u)\dd u .
\end{equation*}
The unique maximum of $E$ on $0<s\le 2-\sqrt3$ is given exactly by
\[
 s_*=\frac{1-\sqrt{1-2q_*}}{1+\sqrt{1-2q_*}},\qquad E(s_*)=f(q_*)-1 .
\]
All three numbers $q_*$, $s_*$ and $E(s_*)$ are transcendental.
\end{prop}
\begin{proof}
Since $(N/q)'=h/q^2$ and
\[
 h'(q)=qf'(q)=\frac{q(1-6q)}{2(1-2q)^2\sqrt{1-3q}},
\]
$h$ increases from zero to $q=1/6$, then decreases strictly to a negative value at $q=1/3$. The positive root therefore gives the unique maximum. Inverting \eqref{params} gives $s_*$, and $N(q_*)=q_*f(q_*)$ gives its value.

Suppose $q=q_*$ were algebraic. Put $y=\sqrt{1-3q}$. By \eqref{Aq} and $h(q)=0$,
\[
 \theta(y)=\arctan\sqrt2-\arctan(\sqrt2\,y)
       =\sqrt2\big(1-y-qf(q)\big).
\]
Thus $\theta=\theta(y)$ is algebraic, and $0<y<1$ gives $\theta>0$. By the Hermite--Lindemann theorem \cite{L82}, $e^{i\theta}$ is transcendental. Yet $e^{i\arctan x}=(1+ix)/\sqrt{1+x^2}$ is algebraic for real algebraic $x$, and $e^{i\theta}$ is the quotient of two such numbers. This contradiction proves that $q_*$ is transcendental. So is $s_*$ by \eqref{params}. Finally, if $a=1+E(s_*)$ were algebraic, the equation $a^2(1-2q_*)^2=1-3q_*$ would make $q_*$ algebraic as well.
\end{proof}

\noindent\textbf{Certified evaluation.} The signs are $h(0.2203936922507)>0$ and $h(0.2203936922508)<0$. Since $s$ increases and $f$ decreases with $q$ on this bracket, we obtain
\[
 \begin{aligned}
 0.1442922822641&<s_*<0.1442922822643,\\
 0.0408948713549&<E(s_*)<0.0408948713551 .
 \end{aligned}
\]
For arbitrary precision, bisect in $y$ on $[1/2,3/5]$ with $q=(1-y^2)/3$. For rational $y$, bound $\theta(y)/\sqrt2$ by successive partial sums of $\sum_{j\ge0}(-2)^jt^{2j+1}/(2j+1)$, where $t=(1-y)/(1+2y)\le1/4$. This follows from the arctangent subtraction formula and the alternating series bound. Since $q_*$ is transcendental, no rational trial point can be a root, so each sign test terminates.
\begin{center}
\small\begin{tabular}{@{}rrrr@{}}
\toprule
$s$ & Printed $E$ & Corrected $E$ & Above the global maximum?\\
\midrule
$0.05$ & $0.042$ & $0.02184934$ & Yes\\
$0.14$ & $0.06$  & $0.04084710$ & Yes\\
$0.20$ & $0.055$ & $0.03133194$ & Yes\\
$0.23$ & $0.013$ & $0.01548287$ & No\\
$2-\sqrt3$ & $-0.022$ & $-0.02653258$ & No\\
\bottomrule
\end{tabular}
\end{center}
{\small\color{muted}Table 1. The last line takes the limit that Einstein denotes by $.27$. At literal $.27$ the radicand is negative. Corrected entries are rounded to eight places.\par}

\medskip
Even the lower rounding endpoints $0.0415$, $0.055$ and $0.0545$ exceed the maximum. The printed $0.06$ exceeds it by $46.7\%$.

\medskip
\noindent\textbf{Earlier estimates and certified bounds.} Geralico, Pompi and Ruffini \cite[p.~155, Eqs.~(47)--(48) and Fig.~1]{GPR12} reported $k_*\approx0.44$, $\R/M\approx4.6$ and a peak height of about $0.04$ in units of rest mass. In their notation $k=2q$ and $\Phi(2q)=2N(q)$ by \eqref{Aq}, so
\[
 E^{\rm sh}_{b}=\frac{\Phi(k)-k}{\Phi(k)}=\frac{E}{1+E}.
\]
This strictly increasing change of scale preserves the unique maximizer. In the same variables, our Lean-verified bounds give
\[
 4.53733493<\R/M<4.53733494,\qquad
 0.03928818604<E^{\rm sh}_{b}<0.03928818605
\]
at the peak. The intervals for $s_*$ and $E(s_*)$ each have width $2\times10^{-13}$. The earlier study did not compare the five printed entries with Einstein's formula.

\medskip
\noindent\textbf{A second discrepancy.} On pp.~935--936 of \cite{E39}, in a different model with $\M=1$, write $s=\sigma_0$. Equations (25)--(26) there give $M=(1-s)^2/[(1+s)\sqrt{1-4s+s^2}]$ and coordinate diameter $D=M/s$. At $s=1/4$ this is $(1.80,7.20)$, where the paper prints $(1.82,7.40)$. Rounding of the input cannot account for the difference. The printed outputs would force $1.815/7.405\le s\le1.825/7.395$, an interval strictly between $0.2$ and $0.25$, on which $M$ increases and stays below $1.80$.

\section{Can the cluster at the peak collapse coherently?}\label{shellsec}
Take a shell with flat interior and Schwarzschild exterior, modeled as one Israel layer whose particles share a radial motion and keep their specific angular momenta $L$. We use the equilibrium distribution of the limiting Einstein cluster from \cite[Appendix~A]{GR09}. With $u=M_{\rm enc}/\R$ and $x=\sqrt{1-2u}$ it satisfies
\begin{equation}\label{spectrum}
 \frac{L^2}{\R^2}=\frac{u}{1-3u},\qquad \frac{\dd\M}{\R}=f(u)\dd u,\qquad
 w(x):=\frac{L^2/\R^2}{1+L^2/\R^2}=\frac{x^{-2}-1}{2},
\end{equation}
so the particle energy $\sqrt{1+L^2/\R^2}\dd\M/\R$ is uniform in $x\in[b,1]$. For $\rho=R/\R$ put $\ell(\rho)=\sqrt{1-2q/\rho}$ and
\begin{equation}\label{J}
 j(\rho)=\int_b^1 e(\rho,x)\dd x,\qquad e(\rho,x)=\sqrt{1-w(x)+w(x)/\rho^2}.
\end{equation}
The junction condition \cite[eq.~(17)]{GR09} is
\begin{equation}\label{junction}
 \sqrt{1+V}-\sqrt{\ell^2+V}=j(\rho)/\rho,\qquad V=\dot\rho^{\,2},
\end{equation}
where the dot is the derivative in proper time divided by $\R$. Put $j_0=\rho(1-\ell)$. The left side of \eqref{junction} decreases strictly from $j_0/\rho$ to zero as $V$ increases from zero. A real radial speed therefore exists exactly when $j\le j_0$, and then
\begin{equation}\label{speed}
 V=\Big(\frac{1-b^2}{2j}-\frac{j}{2\rho}\Big)^2-\ell^2 .
\end{equation}

\medskip
\noindent\textbf{Linear response.} Let $\bar w$ and $\overline{w^2}$ be the means of $w$ and $w^2$ over $x\in[b,1]$. Then $\bar w=(1/b-1)/2$. Linearizing the radial equation \cite[eq.~(16)]{GR09} at $\rho=1$ gives $\ddot\xi=C(s)\xi$ for $\xi=\rho-1$, with
\begin{equation}\label{Cs}
 C(s)=b\big(-2\bar w+\overline{w^2}+\bar w^2\big)+\tfrac14(b^{-2}-1)
 =-\frac{s(11s^2-22s+3)}{3(1+s)(1-s)^2}.
\end{equation}
Its only zero in the range \eqref{params} is $\st=1-2\sqrt{22}/11$, which corresponds to $\R/M=10/3+8\sqrt{22}/33=4.4704\ldots$. The linearized equation is oscillatory below $\st$ and has a growing mode above it.

\begin{thm}[Coherent collapse]\label{shell}
At the mass and particle distribution of the chosen equilibrium, equation \eqref{junction} has a real solution $V$ at every $\rho\in[2q,1)$ if and only if $s\ge\st$. In that case $V>0$ on the whole interval. If $s<\st$, a left neighborhood of $\rho=1$ is forbidden.
\end{thm}
\begin{proof}
Put $J=1-b=j(1)=j_0(1)$. The first derivatives of $j$ and $j_0$ agree at $1$, and
\[
 (j-j_0)''(1)=J(3\bar w-\overline{w^2})-j_0''(1)=-(1/b-1)C(s).
\]
If $C<0$, the difference $j-j_0$ has a strict local minimum equal to zero at $\rho=1$. This proves necessity and the last assertion.

For sufficiency let $z=1/\rho-1>0$. Since $0\le w<1$, squaring verifies
\[
 \sqrt{1+2wz+wz^2}\le 1+wz+\tfrac12 w(1-w)z^2 .
\]
With $\kappa=J\bar w=J^2/(2b)$, integration gives
\begin{equation}\label{upperj}
 j\le J+\kappa z+\tfrac12 J(\bar w-\overline{w^2})z^2 .
\end{equation}
The function $j_0$ satisfies $2j_0-(1+z)j_0^2=1-b^2$. For $\Delta=j_0-J$ this reads $2b\Delta=\Delta^2+zj_0^2$. Hence $\Delta>0$, then $\Delta>\kappa z$, and substitution of the second bound on the right gives
\begin{equation}\label{lowerj}
 j_0>J+\kappa z+\frac{\kappa^2+2J\kappa}{2b}z^2 .
\end{equation}
The quadratic coefficient in \eqref{lowerj} exceeds that in \eqref{upperj} by $(1/b-1)C(s)/2$. If $C\ge0$, then $j<j_0$ for every $\rho\in[2q,1)$, including the case $C=0$ and the endpoint $2q$.
\end{proof}
On a compact interval $[2q,\rho_i]$ with $\rho_i<1$ the speed is bounded away from zero, so the shell reaches $2M$ in finite proper time. The initial speed tends to zero as $\rho_i\uparrow1$. Since $V=O((1-\rho)^2)$, integrating $d\rho/\sqrt V$ back to equilibrium takes infinite proper time. The branch is asymptotic to rest in the past. An exactly static shell does not spontaneously leave equilibrium.

\noindent\begin{minipage}{\textwidth}
\begin{center}
\small\begin{tabular}{@{}lrrrr@{}}
\toprule
Equilibrium & $s$ & $\R/M$ & $E$ & $C$\\
\midrule
Einstein's sample & 0.140000 & 4.64143 & 0.04084710 & $-0.007505$\\
Binding maximum & 0.144292 & 4.53733 & 0.04089487 & $-0.003134$\\
Coherent threshold & 0.147197 & 4.47040 & 0.04087259 & $0$\\
Prose estimate taken literally & 0.150000 & 4.40833 & 0.04080824 & $+0.003159$\\
\bottomrule
\end{tabular}
\end{center}
{\small\color{muted}Table 2. The binding energy falls by only $0.0545\%$ of its peak value between the peak and the coherent threshold.\par}
\end{minipage}

\medskip
At the peak the open interval $(\rho_*\R,\R)$ with $0.9550517<\rho_*<0.9550519$ is forbidden to the coherent shell (Appendix~\ref{app}). Einstein's bound $R>3M$ for circular orbits is correct. Theorem~\ref{shell} shows that the bound does not extend to radial motion, since equilibria with $s\ge\st$ have an inward branch that crosses $3M$ and reaches $2M$. The threshold concerns this dynamical model only.

\section{The gas and its exterior evolution}\label{exsect}
We use the advanced coordinates of Andr\'easson and Rein \cite{AR10}. The metric is
\[
 ds^2=-aB^2\,dv^2+2B\,dv\,dr+r^2d\Omega^2,\qquad a=1-\frac{2m}r,\qquad B(v,\infty)=1 .
\]
Let $p=p_r>0$ be the covariant radial momentum, $\lambda=L^2$ the squared specific angular momentum, $e_r=\sqrt{1+\lambda/r^2}$, and $f(v,r,p,\lambda)$ the phase density of unit-mass particles. The rest-mass measure on a cone is $dN=4\pi^2f\,dr\,dp\,d\lambda$. The characteristic system (2.7)--(2.8) of \cite{AR10} is Hamiltonian in $(r,p)$ with Hamiltonian $BD$, where
\[
 D=\tfrac12\big(ap+e_r^2/p\big),\qquad z=\tfrac12\big(ap-e_r^2/p\big),\qquad D^2=z^2+ae_r^2 ,
\]
and $z$ is the radial velocity in particle proper time. Put
\[
 Y=\frac pB,\qquad Z=\frac{Y^2}{e_r^2},\qquad
 V=\frac{dr}{dv}=\frac{Ba}2-\frac1{2BZ}=\frac{Bz}p .
\]
Write $\av{h}=4\pi^2\int hf\,dp\,d\lambda$, $I=\av p$, $S=\av{e_r^2/p}$, $N_1=\av{\lambda/p}$ and $\Phi=\av{Vp}=B(aI-S)/2$. The radial constraints are
\begin{equation}\label{constraints}
 \frac{B_r}B=\frac Ir,\qquad m_r=\av D,\qquad (mB)_r=\frac{B(I+S)}2 .
\end{equation}

\medskip
\noindent\textbf{Data.} Unless stated otherwise, data are smooth, spherically symmetric and asymptotically flat on the cone $v=0$, with regular center, mass $M>0$, compact phase support, $p>0$ away from the center, and $2m(r)<r$ for $r>0$. No matter enters from past null infinity. A round sphere is \emph{trapped} if $2m>r$. Its two future null expansions are then negative, being $-2/r$ and $aB/r$ along $-\partial_r$ and $\partial_v+(aB/2)\partial_r$.

\begin{prop}[Exterior evolution and continuation]\label{exterior}
Fix $d>0$ and restrict such data to $r\ge d$. There is a smooth ($C^\infty$) solution with these data and the given mass and normalization at infinity on
\[
                  v\ge0,\qquad r\ge d+v .
\]
Uniqueness holds among $C^1$ solutions with compact matter support bounded away from $p=0$ on compact time intervals. The solution agrees with any regular-center development on their common domain. It satisfies $0\le mB\le M$, $0<B\le1$ and $V\le1/2$. No condition is prescribed on the moving boundary.
\end{prop}

\begin{proof}
\emph{Integral equations.}
Put $A=((aB)_r+aB_r)/2=Bm/r^2+\Phi/r$ and $C=A+\partial_v\log B$. For a classical solution the Hamiltonian $BD$ gives $\dot p=F=-\partial_r(BD)$ at fixed momentum. Its first moment yields
\[
 I_v=-\Phi_r+BN_1/r^3-BmI/r^2,\qquad
 C_r=A_r+I_v/r=\frac{B}{r^2}(S+N_1/r^2)-\frac{2mB}{r^3}.
\]
In the new momentum variable the function $g(v,r,Y,\lambda)=f(v,r,BY,\lambda)$ is constant along
\begin{equation}\label{simpleflow}
 \dot r=V,\qquad \dot Y=\frac{\lambda}{r^3BY}-CY,\qquad \dot\lambda=0.
\end{equation}
To construct a solution take these transport equations as the starting point. Given $g$, set
\[
 B^{-2}=1+8\pi^2\int_r^\infty\int Yg(v,s,Y,\lambda)\,dY\,d\lambda\,\frac{ds}{s}.
\]
Use $p=BY$ and $dp=B\,dY$ in the moments. Integrate $(mB)_r$ and $C_r$ from infinity, with $mB=M$ and $C=0$ at infinity. The order is $B,mB,C$. In the vacuum beyond the outer support, $B=1$, $m=M$ and $C=M/r^2$.

\smallskip\noindent\emph{Local fixed point.}
For a short slab $0\le v\le\delta$, choose nested closed boxes in outer radius, positive $Y$ and $\lambda\in[0,\Lambda]$. The initial support fits in the smaller one with strict margins at its outer radius and momentum ends. Allow $\lambda=0$ and $r=d+v$ in both boxes. Take the closed subset of bounded continuous functions on the slab in phase space with initial value $g_0$, nonnegative, zero outside the smaller box, and $\|g-g_0\|_\infty\le\varepsilon$, using the time-independent restriction of $g_0$. It is complete in the uniform metric.

The radial primitives and their first $r$ derivatives are uniformly bounded on the larger box, and $B$ has a positive lower bound there. Indeed the integrals have bounded momentum ranges away from zero, their matter terms vanish beyond the outer cutoff, and the vacuum tail in $C$ is explicit. Differencing the successive primitives bounds their differences by a constant times the uniform difference of the inputs. For example, on an outer interval $[d,D_1]$ and momentum box $[Y_-,Y_+]\times[0,\Lambda]$,
\[
 \|B_g-B_{\tilde g}\|_\infty\le
 2\pi^2\Lambda(Y_+^2-Y_-^2)\log(D_1/d)\,\|g-\tilde g\|_\infty
\]
since $t\mapsto t^{-1/2}$ is $1/2$-Lipschitz on $[1,\infty)$. For the next two primitives the needed moments are $4\pi^2$ times the integrals of $B^2 Yg$, $e_r^2 g/Y$ and $\lambda g/Y$. All denominators have a common positive lower bound. Differentiating at the lower limit gives continuous first spatial derivatives without derivatives of $g$. Thus the vector field has a common spatial Lipschitz constant $L$ and a uniform dependence bound $C_1\|g-\tilde g\|_\infty$. The spatial variables here include $Y,\lambda$.

Initially $mB\ge0$. Take $\varepsilon$ small enough that $mB\ge-d/8$ for every iterate. Hence $aB=B-2mB/r\le5/4$ and $V\le5/8$. Multiply the speeds by a smooth cutoff in $[0,1]$ equal to one near the smaller box and vanishing near the larger outer radius and the larger $Y$ endpoints. There is no inner radial cutoff. Angular momentum is constant, so only labels up to $\Lambda$ are needed. The modified radial speed remains below one. Backward curves stay in the wedge since $r-v$ increases backwards.

Transport $g_0$ by this backward flow. If the speed bound is $D_0$ and $g_0$ has Lipschitz constant $H_0$, choose $\delta D_0$ smaller than the support margins and $H_0\delta D_0\le\varepsilon$. The map preserves the closed set. The uniform difference of the two backward flows is at most $C_1\delta e^{L\delta}\|g-\tilde g\|_\infty$ by Gronwall. Choose $\delta$ further so $H_0 C_1\delta e^{L\delta}<1$. The contraction theorem gives a unique fixed point. Its matter stays where the cutoff equals one. Indeed each nonzero value comes from the initial support, and the displacement estimate applies on every intermediate subinterval. Off the support the equation holds by vanishing and continuity.

\smallskip\noindent\emph{Regularity and reconstruction.}
At the continuous fixed point the vector field $U$ in \eqref{simpleflow} is continuous in time and continuously differentiable in the phase variables. The variational equation gives the spatial derivatives of the backward label map $\Psi_{0,v}$. Its flow property gives $\partial_v\Psi_{0,v}=-D\Psi_{0,v}\,U$, continuously. Thus $g=g_0\circ\Psi_{0,v}$ is $C^1$, including one-sided derivatives on the boundary. Differentiating the primitives in $v$ is now legitimate, and the mixed derivatives commute. Iterating the spatial derivative argument and using transport for time derivatives propagates smooth data. At each order the highest radial derivative of a primitive uses at most one fewer radial derivative of $g$.

The $B$ primitive gives $B_r/B=I/r$, and the $mB$ equation gives $m_r=\av D$. To verify the transport law in $p$, put $h=C-A-\partial_v\log B$. The reconstructed force is $F-hp$. The extra contribution to $I_v$ is
\[
 4\pi^2 h\int p^2 f_p\,dp\,d\lambda=-2hI.
\]
Thus $h_r=2Ih/r$. In the outer vacuum $C=A=M/r^2$ and $\partial_v\log B=0$, so $h=0$. With Hamiltonian transport restored, $D_v=-p m_v/r$ at fixed phase variables and $V=BD_p$ give
\[
 (m_v+\av{VD})_r=-I(m_v+\av{VD})/r,\qquad m_v=-\av{VD},
\]
again using the outer vacuum. These are the independent radial and evolution equations in \cite[Section~2]{AR10}. For clarity, if $E=G-8\pi T$, these equations set the two-dimensional $(v,r)$ block of $E$ to zero. The Vlasov equation gives $\nabla_\alpha T^\alpha{}_\beta=0$ by integration on the mass shell. Spherical symmetry leaves only the equal angular components. The radial contracted Bianchi identity then reads $-2E^\theta{}_\theta/r=0$, proving the remaining equation.

\smallskip\noindent\emph{Boundary and continuation.}
Along $r=d+v$,
\[
                   (d/dv)m=\av{(1-V)D}.
\]
For $-d/4\le m\le0$, one has $1\le a\le3/2$, $V\le3/4$ and $D>0$. Hence this boundary mass cannot decrease through zero. The radial constraint for $mB$ gives $0\le mB\le M$ everywhere. It follows that $V\le1/2$ and the induced metric on the boundary is $B(2-aB)\,dv^2+r^2d\Omega^2$, positive definite. The characteristic argument above gives uniqueness also on overlaps by taking small successive slabs, enlarging the boxes to contain both supports.

On a bounded time interval continuation is possible while $Y+Y^{-1}$ stays bounded on the support. The angular range is fixed, the outer radius grows at most by $v/2$, and $\|g\|_\infty\le\|g_0\|_\infty$. First spatial derivatives of the speeds are controlled by these bounds. More explicitly, the derivatives in $r$ use $B_r,(mB)_r,C_r$, hence undifferentiated local moments only. The flow variational equation therefore bounds the profile Lipschitz constant, so the construction restarts with uniform margins and time. The new inner radius is larger. Higher spatial derivatives stay finite on compact intervals by induction in the differentiated transport equations.

To close this argument, $\int_r^\infty B(I+S)\,ds\le2M$ gives $-4M/r^2\le C\le M/r^2$. With $\theta=\lambda/(r^2+\lambda)$,
\[
 \dot Z=\frac{\theta}{rB}+(\theta aB/r-2C)Z,\qquad
 B^{-1}=1+\int_{s\ge r}\frac{Z B e_s^2}{s p}\,dN .
\]
Write $S_Z(v)$ for the running supremum of $Z$ on the surviving support, with empty supremum zero. Then $B^{-1}\le1+2MS_Z(v)/d$. Every surviving label starts on the initial cone. Integrating its bound and taking the running supremum gives
\[
 S_Z(v)\le S_Z(0)+v/d+\mathcal L\int_0^v S_Z(t)\,dt,\qquad
 \mathcal L=1/d+10M/d^2.
\]
On any compact interval of existence this running supremum is continuous. Indeed $V-1\le-1/2$ at the moving edge, so every exit is transverse and there is no re-entry. Labels surviving up to a given time, including exits at that time, form a closed subset of the compact initial support by continuous dependence. A sequence of later maximizing times converging to the given time therefore cannot give an upward jump from the right. From the left, every surviving endpoint is approached along its own trajectory. Equivalently, one can use the supremum over initial support labels followed up to and including their first exit. Gronwall now gives
\[
 S_Z(v)\le e^{\mathcal L v}\big(S_Z(0)+1/(d\mathcal L)\big)-1/(d\mathcal L)
\]
on every finite interval of existence. Since $Y^2=Ze_r^2$ and $\dot Y\ge-MY/d^2$, continuation follows. If matter has entirely left the wedge the vacuum formulas apply.
\end{proof}

\section{A trapping theorem}\label{trapsec}
Put
\[
 E_*=\frac{Be_r^2}{p}=\frac{e_r^2}{Y},\qquad ZE_*=Y ,
\]
and let the subscript $0$ on $Z$ and $N$ denote values on the initial cone.

\begin{thm}[Trapping from one initial sphere]\label{trap}
Let $R>0$, $d=3R/4$ and
\[
 G_0=R-2m(0,R),\quad q_R=\frac1{B(0,R)},\quad b_d=\frac1{B(0,d)},\quad
 c=\frac1{20}\left[1-\Big(\frac9{11}\Big)^{15/2}\right]>\frac1{26}.
\]
If the exterior $r\ge d+v$ contains no trapped sphere for $0\le v\le R/6$, then for every $k\ge b_d$
\begin{equation}\label{tail}
 \frac{cR}{k}\le\frac{G_0}{q_R}+\int_{\{d\le r\le R,\ Z_0>k\}}E_*(0)\,dN_0 ,
\end{equation}
and consequently
\begin{equation}\label{exptest}
 \frac{G_0}R\ge\frac{c\,q_R}{b_d}\exp\left(-\frac{b_d-q_R}{c}\right).
\end{equation}
Hence failure of either inequality forces a trapped sphere to form in $r\ge d+v$ by advanced time $R/6$.
\end{thm}

\begin{proof}
Proposition~\ref{exterior} supplies the evolution independently of the trapping test. Assume that no trapped sphere forms there, so $0\le a\le1$. Put $w=1+v/d$, so that $1\le w\le11/9$ and $d+v=d\,w$.

\smallskip\noindent\emph{Step 1. The drift coefficient.} Recall from the proof of Proposition~\ref{exterior} the function $C$, which vanishes at infinity and satisfies
\[
 C_r=\frac{B}{r^2}\Big(S+\frac{N_1}{r^2}\Big)-\frac{2u}{r^3},\qquad u=mB .
\]
Since $a\ge0$ and $B\le1$, we have $0\le2u\le r$. Moreover $N_1/r^2\le S$ and $2u_r=B(I+S)$, so
\[
 \Big(C-\frac{4u}{r^2}\Big)_r=\frac{B(S+N_1/r^2)-4u_r}{r^2}+\frac{6u}{r^3}\le\frac3{r^2}.
\]
For the upper estimate keep the coefficient that occurs in the gap equation. Since $aB=B-2u/r$ and $B_r=BI/r$, the $I$ and $u$ terms cancel in the derivative
\[
 \left(C+\frac{aB}{2r}\right)_r
 =\frac{B}{2r^2}\left(S+\frac{2N_1}{r^2}-1\right)\ge-\frac1{2r^2}.
\]
Both primitives vanish at infinity. Integrating inwards gives
\begin{equation}\label{Cbounds}
 -\frac3r+\frac{4u}{r^2}\le C\le C+\frac{aB}{2r}\le\frac1{2r} .
\end{equation}
In particular $-3/r\le C\le 1/(2r)$ independently of $M$. In exterior vacuum the upper bound on the sum is attained.

\smallskip\noindent\emph{Step 2. The metric coefficient.} Along $r=d+v$ the definition of $C$ and \eqref{constraints} give
\[
 (\partial_v+\partial_r)\log B=C-\frac u{r^2}+\frac{\av{(1-V)p}}r\ge-\frac3r .
\]
The lower estimate follows from $C-u/r^2\ge-3/r+3u/r^2$ and $V\le1/2$. Hence $B(v,d+v)\ge w^{-3}/b_d$. As $B$ is nondecreasing in $r$,
\begin{equation}\label{Bbound}
 B^{-1}\le b_d\,w^3\qquad\text{throughout }r\ge d+v .
\end{equation}

\smallskip\noindent\emph{Step 3. Growth of momentum.} With $\theta=\lambda/(r^2+\lambda)\in[0,1)$, differentiation along characteristics gives
\begin{equation}\label{Zdot}
 \dot Z=\frac{\theta}{rB}+\Big(\frac{\theta aB}r-2C\Big)Z,\qquad
 \frac{\dot E_*}{E_*}=C-\frac{\theta aB}r\le\frac1{2r} .
\end{equation}
Here $0\le aB\le1$, so the coefficient of $Z$ is at most $7/r$ by \eqref{Cbounds}. Since $r\ge d\,w$ and $dv=d\,dw$, \eqref{Bbound} yields
\[
 w\frac{dZ}{dw}\le b_dw^3+7Z,\qquad \frac{d}{dw}\frac{Z}{w^7}\le\frac{b_d}{w^5}\le b_d .
\]
Therefore, for $\ell\ge b_d$,
\begin{equation}\label{growth}
 Z_0\le\ell\quad\Longrightarrow\quad Z\le w^7\big(\ell+b_d(w-1)\big)\le\ell\,w^8 .
\end{equation}

\smallskip\noindent\emph{Step 4. A test sphere.} Fix $\ell>k\ge b_d$ and let $\rho(v)$ solve
\[
 \rho'=\frac{aB}2-\frac hB,\qquad h=\frac1{2\ell w^8},\qquad\rho(0)=R ,
\]
with coefficients evaluated at $\rho$. By \eqref{Bbound} its speed is at least $-b_d/(2\ell)>-1/2$, and it is at most $1/2$. Since $R-\tfrac32\cdot\tfrac R6=d$, the sphere stays strictly outside $r=d+v$. The smooth ODE therefore continues through $R/6$. A particle that meets it has relative velocity
\begin{equation}\label{relative}
 V-\rho'=\frac1B\Big(h-\frac1{2Z}\Big),
\end{equation}
which is positive only if $Z>\ell w^8$, hence only if $Z_0>\ell$ by \eqref{growth}.

Let $0\le\chi_0\le1$ be a smooth function of $Z_0$ that vanishes for $Z_0\le k$ and equals one for $Z_0\ge\ell$. Transport it along the flow to $\chi$. Every particle that crosses the test sphere outward then has $\chi=1$. Put
\[
 X=B(v,\rho)\big(\rho-2m(v,\rho)\big),\qquad
 P=\int_{d+v\le r\le\rho(v)}\chi E_*\,dN .
\]
Let brackets with subscript $\rho$ denote moments at the test sphere. With $G=\rho-2m(v,\rho)$, the mass equation $m_v=-\av{VD}$ and the definition of $C$ give
\[
 G'=\rho'+\av{(V-\rho')\,2D}_\rho,\qquad
 (\log B)'=C-\frac u{\rho^2}-\frac{\av{(V-\rho')p}_\rho}{\rho}.
\]
In $X'$ the term $ap$ of $2D$ cancels against the last term, because $G=a\rho$. What remains is
\begin{equation}\label{Xprime}
 X'=\Big(C+\frac{aB}{2\rho}\Big)X-h+\av{(V-\rho')E_*}_\rho .
\end{equation}
Transport of $dN$ along the Hamiltonian flow gives
\begin{align*}
 P'&=-\av{(V-\rho')\chi E_*}_\rho-\av{(1-V)\chi E_*}_{d+v}+\int_{d+v\le r\le\rho}\chi\dot E_*\,dN\\
 &\le-\av{(V-\rho')E_*}_\rho+\frac{P}{2(d+v)}.
\end{align*}
The inequality uses $V\le1/2$, the bound on $\dot E_*$ in \eqref{Zdot}, and the sign of the flux. Where $\chi<1$ the relative velocity is nonpositive, so $\chi$ only reduces the inward contribution. The estimate holds for matter that enters and leaves repeatedly.

The boundary fluxes cancel in the upper bound. Since $X\ge0$, the joint estimate \eqref{Cbounds} gives
\[
 (X+P)'\le\frac{X+P}{2(d+v)}-h .
\]
Set $t=\sqrt w$, $t_1=\sqrt{11/9}$ and $W(t)=(X+P)/R$. Since $dv/dt=2d\,t$ with $d=3R/4$, we obtain
\[
 W'(t)\le W(t)/t-\frac3{4\ell t^{15}},\qquad
 \frac{d}{dt}\frac{W(t)}t\le-\frac3{4\ell t^{16}}.
\]
Integrating up to $t_1$ and using $W(t_1)\ge0$ gives
\[
 W(1)\ge\frac3{4\ell}\int_1^{t_1}t^{-16}\,dt=\frac c\ell .
\]
Here $W(1)=G_0/(q_R R)+P(0)/R$, and $P(0)$ is at most the integral in \eqref{tail}. That bound is independent of $\ell$. Let $\ell\downarrow k$ to obtain \eqref{tail}.

\smallskip\noindent\emph{Step 5. Integration over thresholds.} Put $X_0=G_0/(q_RR)$, let $d\mu=E_*(0)\,dN_0/R$ on $\{d\le r\le R\}$ and let $T(k)=\mu\{Z_0>k\}$. By \eqref{tail}, $c/k\le X_0+T(k)$ for $k\ge b_d$. Since $T$ is nonincreasing, $c/b_d\le X_0+T(k)$ for $0\le k<b_d$. Integrate over $0\le k\le K$ with $K\ge b_d$ and use $\int_0^KT\,dk\le\int Z_0\,d\mu$:
\[
 c\Big(1+\log\frac K{b_d}\Big)\le KX_0+\int Z_0\,d\mu .
\]
The first constraint in \eqref{constraints} reads $-\partial_r(1/B)=\av Y/r$, and $Z_0E_*(0)=Y$. Thus
\[
 \int Z_0\,d\mu=\frac1R\int_d^Rr\Big(-\partial_r\frac1{B(0,r)}\Big)dr\le b_d-q_R .
\]
The choice $K=b_d\exp((b_d-q_R)/c)$ gives $c\le KX_0$, which is \eqref{exptest}.
\end{proof}

\begin{rem}[A better constant for $R\ge2M$]\label{better}
Now $2u\le R$ as well. The derivative $(C-4u/r^2)_r$ is bounded above by $\min(3/r^2,3R/r^3)$. Integration from infinity gives
\[
 C-\frac{4u}{r^2}\ge
 \begin{cases}-3/r+3/(2R),&d\le r\le R,\\-3R/(2r^2),&r\ge R.\end{cases}
\]
Hence $C\ge-15/(8r)$. In Step 3 the coefficient $7$ can be reduced to $5$ since $1+2(15/8)<5$. Integrating $(Z/w^5)'\le b_d/w^3$ in $w$ gives $Z\le\ell w^6$ when $Z_0\le\ell$. Take $h=1/(2\ell w^6)$ and integrate $t^{-12}$ in Step 4. Both conclusions hold with
\[
 c'=\frac3{44}\left[1-\Big(\frac9{11}\Big)^{11/2}\right]=0.04556962\ldots>\frac1{22}.
\]
\end{rem}

\begin{cor}[Cost of avoiding a trapped sphere]\label{cost}
If no trapped sphere forms in $r\ge d+v$ by time $R/6$, then
\[
 (b_d-q_R)+c\log\frac{b_d}{q_R}\ \ge\ c\log\frac{cR}{G_0}.
\]
In particular, a sequence of data with $G_0/R\to0$ and $b_d-q_R$ bounded eventually forms trapped spheres, whatever its masses, radii and largest momenta.
\end{cor}
\begin{proof}
The inequality is the logarithm of \eqref{exptest}. As $q_R\ge1$, the ratio $b_d/q_R$ is bounded when $b_d-q_R$ is.
\end{proof}

\noindent\textbf{How strong is the test?} If $Z_0\le k$ for all matter in $3R/4\le r\le R$ and $k\ge b_d$, the integral in \eqref{tail} vanishes and $G_0<cq_RR/k$ suffices. This form is polynomial in the momentum bound. The form \eqref{exptest} needs no such bound and pays for it exponentially. At $R=2M$, $b_d=2$ and $q_R\ge1$, the sufficient cutoff on $G_0/M$ from the improved constant is at least $c'e^{-1/c'}=1.34377\ldots\times10^{-11}$. In particular $G_0/M\le1.3\times10^{-11}$ suffices. Failure of the test gives no prediction.

\medskip
\noindent\textbf{Trapped spheres and black holes.} Our conclusion is local. Dafermos \cite{D05} proves completeness of future null infinity and event-horizon formation under global hypotheses for spherically symmetric spacetimes with a trapped surface. Dafermos and Rendall \cite{DR05} prove the requisite extension principle for spherical Einstein--Vlasov Cauchy developments. Applying those results would require an embedding in a development satisfying all their hypotheses. We infer only a trapped sphere in our exterior.

\section{Einstein's distribution as a gas}\label{einsteingas}
Let $\nu$ be a finite measure on $\lambda\ge0$, the rest-mass distribution in squared angular momentum. Put $H=2M$ and
\[
 J_r(\nu)=\int e_r(\lambda)\,d\nu(\lambda),\qquad
 U(r)=r\Big(1-\sqrt{1-H/r}\Big)\quad(r\ge H).
\]
$J_r$ is the least energy that angular motion requires at radius $r$, and $U$ is the Brown--York energy on the standard static Schwarzschild slice, with the horizon value taken by continuity \cite{Sz09}. For the equilibrium distribution \eqref{spectrum}, $J_r/\R=j(r/\R)$.

\subsection{The forbidden interval}
\begin{prop}[Concentration bound]\label{concentration}
Suppose that on some ingoing cone the entire gas lies in $r_1\le r\le r_2$ with $r_1>H$ and vacuum center. If its angular distribution is $\nu$ and its mass is $M$, then $J_{r_2}(\nu)\le U(r_1)$.
\end{prop}
\begin{proof}
The equation $m_r=\av D$ is linear in $m$ with nonnegative source and $m=0$ at $r_1$. At $m=M$ its right side is nonnegative for $r>H$, so integration backwards from $m(r_2)=M$ gives $0\le m\le M$. Hence $a>0$ and $D\ge\sqrt a\,e_r\ge\sqrt{1-2m/r_1}\,e_{r_2}$. Therefore
\[
 J_{r_2}(\nu)\le\int_{r_1}^{r_2}\frac{m_r\,dr}{\sqrt{1-2m/r_1}}=U(r_1).\qedhere
\]
\end{proof}
The bound involves one cone only. It holds for every history of earlier crossings and for both signs of the radial velocity.

\begin{cor}[The peak distribution near $\R$]\label{spread}
At $s=s_*$ no cone can carry the whole gas with Einstein's angular distribution in
\[
             0.96999622\,\R\le r\le 0.97\,\R .
\]
\end{cor}
\begin{proof}
Take $\R=1$ and $J=j(0.97)$. The bounds of Appendix~\ref{app} give $M<J<2M$ and $J^2/[2(J-M)]<0.96999622$. The function $U$ decreases on $r>2M$, and $J^2/[2(J-M)]$ is the radius at which it equals $J$. Hence $U(0.96999622)<J$, which contradicts Proposition~\ref{concentration}.
\end{proof}
This argument obstructs extreme concentration at the specified radius. The excluded layer has thickness $3.78\times10^{-6}\R$. A wide cloud may cross it in parts.

\subsection{Just outside the Schwarzschild radius}
Write $x=p/e_r$. In vacuum outside the gas $B=1$ and $x^2=Z$.

\begin{thm}[Sharp momentum ceiling]\label{ceiling}
Fix $P>0$, $M>0$ and a nonzero finite measure $\nu$ on $[0,\infty)$ with $J_H(\nu)<\infty$. Consider data with vacuum center, mass $M$, all matter in $H<r<H+\epsilon$, and $0<x\le P$. A sequence of such data with $\epsilon\downarrow0$ and angular distributions converging weakly to $\nu$ exists if and only if
\begin{equation}\label{sharpbound}
 \frac{J_H(\nu)}H\le\mathcal F(P),\qquad
 \mathcal F(P)=\begin{cases}\log(1+P^2)/P,&0<P\le1,\\
                1-(1-\log 2)/P,&P\ge1 .
 \end{cases}
\end{equation}
If the inequality is strict and $\nu$ has a smooth compactly supported density, every member can have angular distribution exactly $\nu$. All such data with
\begin{equation}\label{width}
 \epsilon<\frac{2M}{22\,(1+P^2)\,e^{2P^2}}
\end{equation}
form a trapped sphere.
\end{thm}

\begin{proof}
\emph{Necessity.} Put $\eta=1-2m/H\in[0,1]$. As in Proposition~\ref{concentration}, $0\le m\le M$, so $a\ge\eta$ and
\[
 \frac{D}{e_r}\ge \beta_P(\eta):=\min_{0<x\le P}\frac{\eta x+x^{-1}}2
 =\begin{cases}
 (\eta P+P^{-1})/2,&\eta P^2\le1,\\
 \sqrt\eta,& \eta P^2\ge1 ,
 \end{cases}
\]
with minimizer $x_P(\eta)=\min(P,\eta^{-1/2})$ and $x_P(0)=P$. Integration of $m_r=\av D$ gives, for the actual distribution $\nu_\epsilon$,
\[
 J_{H+\epsilon}(\nu_\epsilon)
 \le\int_0^M\frac{dm}{\beta_P(1-2m/H)}
 =\frac H2\int_0^1\frac{d\eta}{\beta_P(\eta)}=H\mathcal F(P).
\]
Since $e_{H+\epsilon}\ge He_H/(H+\epsilon)$, bounded continuous truncations of $e_H$ allow passage to the weak limit.

\smallskip\noindent\emph{The limiting profile.} The function $\mathcal F$ increases continuously from zero to one. On $(0,1]$ this follows from $2t/(1+t)>\log(1+t)$ for $0<t\le1$. Choose $0<Q\le P$ with $J:=J_H(\nu)=H\mathcal F(Q)$ and define $m_0(t)$ by
\[
 t=\frac1J\int_0^{m_0(t)}\frac{dm}{\beta_Q(1-2m/H)},\qquad 0\le t\le1 .
\]
Then $m_0(1)=M$, the profile $x_0(t)=x_Q(1-2m_0(t)/H)$ is positive and continuous, and
\[
 m_0'=\tfrac J2\big[(1-2m_0/H)x_0+1/x_0\big].
\]

\smallskip\noindent\emph{Smooth data.} Let $h_\epsilon$ be a smooth probability density supported in $[H+\epsilon/4,H+3\epsilon/4]$ and positive inside, and put $t(r)=\int_0^rh_\epsilon$. Let $n$ be a smooth compactly supported angular density, $\psi$ an even smooth probability density of small support, and $\tilde x(t)$ a smooth positive profile. Prescribe
\begin{equation}\label{prescribe}
 4\pi^2f(0,r,p,\lambda)=h_\epsilon(r)\,n(\lambda)\,
 \frac{\psi\big(\log[\,p/(e_r(\lambda)\,\tilde x(t(r)))]\big)}{p}.
\end{equation}
The substitution $\xi=\log[p/(e_r\tilde x)]$ shows that the angular distribution is $n\,d\lambda$. With $\gamma=\int e^\xi\psi\,d\xi=\int e^{-\xi}\psi\,d\xi$ the mass equation becomes
\begin{equation}\label{massode}
 \frac{dm}{dt}=\frac{\gamma J_{r(t)}(n)}{2}\Big[\Big(1-\frac{2m}{r(t)}\Big)\tilde x+\frac1{\tilde x}\Big],\qquad m(0)=0 .
\end{equation}
Data with $m(1)=M$ are untrapped, by the comparison in Proposition~\ref{concentration}. It remains to meet $m(1)=M$ exactly.

\smallskip\noindent\emph{Weak convergence, with equality allowed.} Approximate $\nu$ by smooth compactly supported densities whose $e_H$ moments also converge, and $x_0$ uniformly by smooth positive profiles strictly below $P$. Let the support of $\psi$ shrink so that $x\le P$. Multiply the angular density by a scalar $\alpha$ near one. Since $He_H/(H+\epsilon)\le e_r\le e_H$, the coefficients of \eqref{massode} converge uniformly to those of $m'=\tfrac{\alpha J}2[(1-2m/H)x_0+1/x_0]$. At $\alpha=1$ the derivative $\omega=\partial_\alpha m$ satisfies $\omega'+(Jx_0/H)\omega=m_0'$ and $\omega(0)=0$, so $\omega(1)>0$. A strict bracket for $m(1)=M$ therefore persists at positive thickness. Shrinking brackets give $\alpha\to1$ with $m(1)=M$ exactly.

\smallskip\noindent\emph{Exact distribution under strict inequality.} Now $Q<P$. Keep $n\,d\lambda=\nu$ and replace $x_0$ by $\tau x_0$ with $\tau$ near one. The derivative of the limiting solution at $\tau=1$ satisfies
\[
 \omega'+(Jx_0/H)\omega=\tfrac J2\big[(1-2m_0/H)x_0-1/x_0\big],\qquad\omega(0)=0 .
\]
The right side is nonpositive because $x_0$ minimizes under the cap $Q$, and it is strictly negative near $t=1$, where $1-2m_0/H$ is small. Hence $\omega(1)<0$. The bracket is strict again, and adjusting $\tau$ gives $m(1)=M$ with the distribution unchanged.

\smallskip\noindent\emph{Trapping.} Apply Theorem~\ref{trap} with $R=H+\epsilon$. All matter lies below $R$, so $q_R=1$ and $G_0=\epsilon$. On the support $2D\ge e_r^2/p\ge p/P^2$, hence $\int p\,dN_0\le2MP^2$. Since all matter lies in $r>H$, $I(0,s)=0$ for $s\le H$. Thus even for $r<H$, \eqref{constraints} gives
\[
 \log\frac1{B(0,r)}=\int_r^\infty\frac{I(0,s)}s\,ds
 \le\frac1H\int p\,dN_0\le P^2 .
\] Take $k=(1+P^2)e^{2P^2}$. Then $k\ge b_d$ and $Z_0=x^2/B^2\le P^2e^{2P^2}<k$, so the integral in \eqref{tail} vanishes. Since $R\ge H$, Remark~\ref{better} applies. Inequality \eqref{width} gives $\epsilon<c'R/k$, contradicting the no-trapping bound.
\end{proof}

\begin{rem}
A ceiling is not needed for trapping. If only $\int p\,dN_0\le A$ is imposed, then $b_d\le e^{A/H}$, and Corollary~\ref{cost} shows that all sufficiently thin clouds outside $2M$ form trapped spheres.
\end{rem}

\begin{cor}[The peak distribution near $2M$]\label{peakgas}
Let $\nu$ be Einstein's angular distribution at $s=s_*$. Then $J_H(\nu)/H=0.738779049\ldots$, and data as in Theorem~\ref{ceiling} with angular distributions converging to $\nu$ exist exactly when $P\ge P_{\min}$, where
\[
 P_{\min}=\frac{1-\log 2}{1-J_H/H},\qquad
          1.174686866<P_{\min}<1.174686867 .
\]
All sufficiently thin members form trapped spheres.
\end{cor}
\begin{proof}
Since $J_H/H>\log2=\mathcal F(1)$, the second branch of \eqref{sharpbound} applies. Appendix~\ref{app} describes the enclosure.
\end{proof}

Near $\R$ the coherent shell is blocked, and Corollary~\ref{spread} excludes extreme concentration of a gas with the peak angular distribution. Near $2M$ sufficiently thin clouds with a fixed momentum ceiling form trapped spheres. We prepare these clouds near $2M$. Whether they can reach that region from the equilibrium in Theorem~\ref{shell} remains open.

\section{Clouds far from the center}\label{far}
Theorem~\ref{trap} needs a sphere of high initial compactness. The next result needs none. It allows an exceptional population of any momentum if its weight is small.

\begin{prop}[Incoming clouds]\label{incoming}
Put $\Upsilon=r^2Z$, $T=9M/184$ and $r_*=7M/4$. Let
\[
 \mathcal B=\{r_0\ge r_*-T/2,\ \Upsilon_0>M^2/32\}
\]
be a set of initial labels, where $r_0$ is the initial radius. If
\begin{equation}\label{badmass}
 \int_{\mathcal B}\big(1+2\Upsilon_0/r_*^2\big)E_*(0)\,dN_0<\frac{3M}{16},
\end{equation}
a trapped sphere forms in $r\ge 3M/2+v$ by advanced time $T$.
\end{prop}
\begin{proof}
Use Proposition~\ref{exterior} with $d=3M/2$ and put $\mathcal L=1/d+10M/d^2=46/(9M)$, so that $\mathcal LT=1/4$. Suppose that no trapped sphere forms. The proof of Proposition~\ref{exterior} gives $-4M/r^2\le C\le M/r^2$. By \eqref{Zdot}, $\dot E_*/E_*\le M/d^2\le\mathcal L$, so $E_*(v)\le e^{1/4}E_*(0)\le\tfrac43E_*(0)$. Also
\[
 \dot\Upsilon=-(1-\theta)\frac rB+\Big(\frac{(1+\theta)aB}r-2C\Big)\Upsilon\le2\mathcal L\Upsilon ,
\]
hence $(1-2\mathcal Lv)\Upsilon(v)\le\Upsilon_0$ and $\Upsilon\le2\Upsilon_0$.

Consider a particle with $r(T)\ge r_*$. Since $V\le1/2$, it has $r_0\ge r_*-T/2$. Its reciprocal radius satisfies
\[
 \Big(\frac1r\Big)'=-\frac{aB}{2r^2}+\frac1{2B\Upsilon}\ge-\frac1{2d^2}+\frac{1-2\mathcal Lv}{2\Upsilon_0}.
\]
If $\Upsilon_0\le M^2/32$, integration gives
\[
 \frac1{r(T)}\ge-\frac T{2d^2}+\frac{3T}{8\Upsilon_0}\ge\frac{53}{92M}>\frac4{7M},
\]
a contradiction. So every particle outside $r_*$ at time $T$ comes from $\mathcal B$. For such a particle
\[
 B\big(p+e_r^2/p\big)=(1+B^2Z)E_*\le\big(1+2\Upsilon_0/r_*^2\big)\tfrac43E_*(0).
\]
Integrate the last equation in \eqref{constraints} from $r_*$ to infinity at $v=T$. Since $2mB\le r_*$ there,
\[
 \frac M4=2M-r_*\le2\big(M-mB(T,r_*)\big)\le\frac43\int_{\mathcal B}\big(1+2\Upsilon_0/r_*^2\big)E_*(0)\,dN_0 ,
\]
which contradicts \eqref{badmass}.
\end{proof}
The condition $\Upsilon_0\le M^2/32$ describes fast, nearly radial infall. The energy $BD$ of such a particle is at least $Be_r^2/(2p)\ge2\sqrt2\,\sqrt\lambda/M$, so its ratio of angular momentum to energy is at most $M/(2\sqrt2)$.

\begin{prop}[Escape in advanced time]\label{escape}
Suppose that all initial matter lies at $r\ge S_0>2M$. Put
\[
 F=1-2M/r,\qquad \eta=1-2M/S_0,\qquad K=F^2Z .
\]
If initially $K>2$ and $K-\log Z>2-\log2$ on the support, the solution exists for all $v\ge0$ and its matter stays in $r\ge S_0+\eta v/4$. Every fixed ball eventually becomes vacuum, and no trapped sphere forms.
\end{prop}
\begin{proof}
While the matter stays in $r\ge S_0$, the interior is vacuum with $m=0$. From \eqref{constraints}, $(raB)_r=B-\av{E_*}\le1$, so $1\ge B\ge aB\ge F\ge\eta$ on $r\ge S_0$. As before $C\le M/r^2$. Put $\beta=2M/r^2$. Along characteristics
\[
 \dot F=\beta V,\qquad \dot Z\ge-\beta Z,\qquad V\ge\frac F2-\frac1{2FZ}.
\]
While $K\ge1$,
\[
 \frac{d}{dv}(K-\log Z)=2F\beta VZ+\Big(F^2-\frac1Z\Big)\dot Z
 \ge2F\beta Z\Big(\frac F2-\frac1{2FZ}\Big)-\beta(K-1)=0 .
\]
At a first time with $K=2$ we would have $Z\ge2$ and $K-\log Z\le2-\log2$, a contradiction. Hence $K>2$ and $V>F/4\ge\eta/4$. Compactness of the support closes the argument.

On a finite interval the lower bounds on $B$ and $Z$ keep $p=Be_r\sqrt Z$ away from zero, and $\dot Z\le1/(S_0\eta)+(1/S_0+8M/S_0^2)Z$ bounds it above. The continuation criterion \cite[Theorem~2.1]{AR10} gives existence for all $v\ge0$. Here one needs the full interior development, since $S_0+\eta v/4$ grows more slowly than $d+v$. The interior has $m=0$ and elsewhere $aB>0$, so no sphere is trapped.
\end{proof}

\section{Identical enclosed mass and opposite outcomes}\label{secpair}
\begin{thm}\label{pair}
Fix $M>0$. There are pairs of data with the same function $m(0,r)$, one of which forms a trapped sphere while the other escapes in the sense of Proposition~\ref{escape}. The pairs can be chosen with $\sup_r2m(0,r)/r$ tending to zero. They can also be chosen with this supremum tending to one and $\min_r B(0,r)$ tending to zero for both members. In this second family the trapping member may include an arbitrarily fast population carrying more than a third of the initial $I$ moment wherever matter is present.
\end{thm}
\begin{proof}
Choose a smooth nondecreasing profile $m$ that vanishes for $r\le S_0$ and equals $M$ for $r\ge R$, where $2M<S_0<R$. In the annulus take a smooth momentum density $\psi(r,p,\lambda)\ge0$ with compact support in $p>0$ and positive integral, use $a=1-2m/r$ in $D$, and set
\[
 f_0=\frac{m'(r)\,\psi}{4\pi^2\int D\psi\,dp\,d\lambda}.
\]
Then $m_r=\av D$ holds identically and the remaining constraint determines $B$. For the escaping member take $x=p/e_r\ge4/\eta^2$ with $\eta=1-2M/S_0$. As $B\le1$ and $F\ge\eta$, this gives $\sqrt Z\ge4/F^2$. Hence $K\ge4\sqrt Z>2$, and $\log Z\le2(\sqrt Z-1)$ gives $K-\log Z>2$. Proposition~\ref{escape} applies.

\smallskip\noindent\emph{Small compactness.} Take $S_0>4M$ and $R=2S_0$. For the other member take $0<x\le M/(32S_0)$. There $B\ge F>1/2$, so $\Upsilon_0=r^2x^2/B^2\le M^2/64$ and the set $\mathcal B$ is empty. Proposition~\ref{incoming} applies. The compactness is at most $2M/S_0$.

\smallskip\noindent\emph{Compactness tending to one.} For integers $n\ge1$ put
\[
 u=n^2,\qquad \epsilon=\frac{2M}{400u^3},\qquad S_0=2M+\epsilon/2,\qquad R=2M+\epsilon .
\]
Let $Q=I/S$ on the matter, a weighted mean of $x^2$. The constraints give
\begin{equation}\label{logB}
 (\log B)_r=\frac{2m'}{r(1+1/Q)-2m}.
\end{equation}
If $Q\ge u$, replace $r(1+1/Q)$ by its upper bound $D_+=R(1+1/u)$. Since $B(0,R)=1$, the value of $1/B$ on the vacuum side $r\le S_0$ is at least $D_+/(D_+-2M)$, which tends to infinity with $n$. This covers the escaping member, since $\eta^{-1}=1+4M/\epsilon$ makes $x^2\ge16/\eta^4\ge u$.

For the trapping member choose any $L_0\ge100u^2$. Mix smooth populations with $n<x<1.1n$ and $L_0<x<2L_0$ to give $Q=2u$ exactly. Indeed, for each population take $\psi_i=\phi_i(x)\xi(\lambda)$ with smooth bumps and the same angular factor, normalized so that $\int x\phi_i(x)\,dx=1$. Substitution $p=e_rx$ gives identical $I$ moments before the common normalization by $m'$. The two ratios $uS/I$ are constants $s_1\in[100/121,1]$ and $s_2\in[0,10^{-4}]$. The unique weight $\alpha$ solving
\[
 (1-\alpha)s_1+\alpha s_2=1/2
\]
lies in $(1/3,2/3)$. This is the fraction of $I$ carried by the fast population. Changing $L_0$ and retuning $\alpha$ leaves $m$ and, by \eqref{logB}, $B$ unchanged within the trapping family.

Since $Q=2u$, integration of \eqref{logB} gives $b_d\le1+2u\le3u$ using $r(1+1/Q)\ge2M(1+1/(2u))$. Take $k=12u^3\ge b_d$. The slow population satisfies $Z_0\le1.21u(3u)^2<k$. For the fast one $E_*=Bp/x^2\le p/(10^4u^4)$. Moreover $2m'\ge S=I/(2u)$, so $\int p\,dN_0\le4Mu$. With $q_R=1$ the right side of \eqref{tail}, multiplied by $k/R$, is at most
\[
 12u^3\left(\frac1{400u^3}+\frac{2u}{10^4u^4}\right)
 =\frac{81}{2500}<\frac1{26}<c .
\]
Theorem~\ref{trap} therefore forces trapping without any upper bound on $L_0$. Meanwhile $2m(0,R)/R=2M/R\to1$. At this very radius the metric-only test eventually gives no conclusion. Indeed $b_d\ge D_+/(D_+-2M)\sim u$, so its cutoff decays exponentially in $u$, whereas $G_0/R=1/(400u^3+1)$.
\end{proof}
Opposite outcomes are to be expected when momenta point in opposite directions. Andr\'easson's solutions with a complete regular past \cite{A12} already give an example on spacelike slices by reversal of time. The theorem adds that the full mass function can agree on an ingoing cone at arbitrarily small compactness, and also in a limit in which the metric coefficient degenerates for both members. There is a third possibility. Static shells \cite{R99} keep their matter in a bounded region and form no trapped sphere.

\section{Discussion}\label{discussion}
\noindent\textbf{Einstein's paper.} The errors in the table do not affect his argument for an interior maximum of the binding energy. The corrected peak at $\R/M=4.5373\ldots$ lies on the oscillating side of the coherent threshold at $4.4704\ldots$. The threshold is a property of one dynamical completion of his model, and Einstein made no prediction about it. We found no earlier correction of the table and make no claim of priority.

\medskip
\noindent\textbf{Binding energy and stability.} The relation between maximal binding and the onset of instability has been studied numerically for steady states of the Einstein--Vlasov system \cite{AR06,GSR21}. Lin and Wang \cite{LW26} show that in smooth families the first binding maximum can precede or follow the onset of radial instability. For Einstein's shell the maximum comes first. The local stability limit $6M$ for single circular orbits is classical \cite{Gair01}.

\medskip
\noindent\textbf{Trapping.} Theorem~\ref{trap} uses two cancellations and a signed flux estimate. The weight $B$ cancels the $ap$ term of the flux in $X'$. The energy $E_*$ stored inside the test sphere bounds what later crossings can remove. In the absence of trapped spheres, $2mB\le r$ gives bounds on $C$ that contain no mass. The joint drift $C+aB/(2r)$ removes the local $I$ term and improves the integrating factor. Integration over thresholds then replaces the momentum distribution by the metric. The short-pulse criterion of Shiromizu, Izumi and Yoshida \cite{SIY26} instead assumes a hierarchy of estimates in double-null coordinates. Characteristic problems for Vlasov matter are treated in \cite{CBC12,Mos18}. Kehle and Unger \cite{KU24} construct families of charged collisionless matter that interpolate between dispersion and collapse. Global existence for outgoing matter, with completeness of causal geodesics, is due to Andr\'easson, Kunze and Rein \cite{AKR08}. Proposition~\ref{escape} gives a different sufficient condition and concerns the support of the matter only.

\medskip
\noindent\textbf{Open problems.} Three questions remain. Is the exponential dependence on $b_d$ in \eqref{exptest} necessary? Which clouds eventually reach a cone on which the test succeeds? Can a smooth gas prepared near the equilibrium of maximal binding reach $2M$? The results here do not classify clouds that stay bound, escape in part, or lie near the threshold of collapse.

\appendix
\section{The forbidden interval at the binding peak}\label{app}
Write $y=1-1/\rho$ and $g(y)=j-j_0$. For $2q<\rho<\infty$, differentiation of $\rho\sqrt{1-(1-x^2)/\rho}$ in $x$ gives $j_0=\int_b^1x\,[1-(1-x^2)/\rho]^{-1/2}\dd x$. The integrand of $g$ is therefore
\[
 \Delta(y,x)=\sqrt{1-2wy+wy^2}-(1+2wy)^{-1/2}.
\]
Both $\Delta(0,x)$ and $\Delta_y(0,x)$ vanish, and for $0<w<1$
\[
 \Delta_{yyy}=\frac{3w^2(1-w)(1-y)}{(1-2wy+wy^2)^{5/2}}
       +\frac{15w^3}{(1+2wy)^{7/2}}>0 .
\]
Thus $g(y)/y^2=\int_0^1(1-\sigma)g''(\sigma y)\dd\sigma$ is strictly increasing, with value $-(1/b-1)C(s)/2$ at $y=0$. So $g$ has at most one zero other than $y=0$. For $s<\st$ that zero, when it exists in $2q<\rho<1$, is the inner end of the forbidden interval.
\begin{center}
\begin{tikzpicture}[x=1cm,y=.86cm,font=\footnotesize]
\fill[sea!6] (0,0) rectangle (12,2.87);
\fill[rust!6] (0,-1.32) rectangle (12,0);
\foreach \x/\lab in {0/0.90,4/0.95,8/1.00,12/1.05}{
 \draw[muted!30] (\x,-1.32)--(\x,2.87);
 \node[below] at (\x,-1.32) {\lab};}
\foreach \y/\lab in {-1/-0.005,0/0,1/0.005,2/0.010}{
 \draw[muted!25] (0,\y)--(12,\y);
 \node[left] at (0,\y) {$\lab$};}
\draw[muted] (0,0)--(12,0);
\draw[dashed,muted] (8,-1.32)--(8,2.87);
\draw[sea,thick] plot coordinates {(0.00000,1.025207) (0.20000,0.971279) (0.40000,0.918121) (0.60000,0.865723) (0.80000,0.814073) (1.00000,0.763161) (1.20000,0.712976) (1.40000,0.663507) (1.60000,0.614745) (1.80000,0.566678) (2.00000,0.519298) (2.20000,0.472594) (2.40000,0.426556) (2.60000,0.381176) (2.80000,0.336443) (3.00000,0.292349) (3.20000,0.248884) (3.40000,0.206039) (3.60000,0.163806) (3.80000,0.122176) (4.00000,0.081141) (4.20000,0.040692) (4.40000,0.000820) (4.60000,-0.038482) (4.80000,-0.077222) (5.00000,-0.115408) (5.20000,-0.153049) (5.40000,-0.190151) (5.60000,-0.226722) (5.80000,-0.262769) (6.00000,-0.298301) (6.20000,-0.333324) (6.40000,-0.367844) (6.60000,-0.401870) (6.80000,-0.435408) (7.00000,-0.468464) (7.20000,-0.501046) (7.40000,-0.533159) (7.60000,-0.564811) (7.80000,-0.596008) (8.00000,-0.626756) (8.20000,-0.657061) (8.40000,-0.686929) (8.60000,-0.716366) (8.80000,-0.745379) (9.00000,-0.773972) (9.20000,-0.802152) (9.40000,-0.829924) (9.60000,-0.857295) (9.80000,-0.884268) (10.00000,-0.910850) (10.20000,-0.937047) (10.40000,-0.962862) (10.60000,-0.988302) (10.80000,-1.013372) (11.00000,-1.038076) (11.20000,-1.062419) (11.40000,-1.086407) (11.60000,-1.110043) (11.80000,-1.133334) (12.00000,-1.156283)};
\draw[ink,thick] plot coordinates {(0.00000,1.851221) (0.20000,1.791380) (0.40000,1.732364) (0.60000,1.674162) (0.80000,1.616762) (1.00000,1.560152) (1.20000,1.504322) (1.40000,1.449260) (1.60000,1.394955) (1.80000,1.341397) (2.00000,1.288575) (2.20000,1.236479) (2.40000,1.185098) (2.60000,1.134423) (2.80000,1.084443) (3.00000,1.035149) (3.20000,0.986531) (3.40000,0.938579) (3.60000,0.891285) (3.80000,0.844640) (4.00000,0.798633) (4.20000,0.753257) (4.40000,0.708503) (4.60000,0.664361) (4.80000,0.620824) (5.00000,0.577883) (5.20000,0.535530) (5.40000,0.493756) (5.60000,0.452555) (5.80000,0.411918) (6.00000,0.371836) (6.20000,0.332304) (6.40000,0.293313) (6.60000,0.254855) (6.80000,0.216924) (7.00000,0.179512) (7.20000,0.142613) (7.40000,0.106219) (7.60000,0.070323) (7.80000,0.034919) (8.00000,0.000000) (8.20000,-0.034440) (8.40000,-0.068409) (8.60000,-0.101911) (8.80000,-0.134955) (9.00000,-0.167544) (9.20000,-0.199687) (9.40000,-0.231389) (9.60000,-0.262655) (9.80000,-0.293491) (10.00000,-0.323904) (10.20000,-0.353899) (10.40000,-0.383481) (10.60000,-0.412657) (10.80000,-0.441430) (11.00000,-0.469807) (11.20000,-0.497793) (11.40000,-0.525394) (11.60000,-0.552613) (11.80000,-0.579456) (12.00000,-0.605929)};
\draw[rust,thick] plot coordinates {(0.00000,2.681220) (0.20000,2.615507) (0.40000,2.550674) (0.60000,2.486708) (0.80000,2.423596) (1.00000,2.361327) (1.20000,2.299889) (1.40000,2.239271) (1.60000,2.179460) (1.80000,2.120445) (2.00000,2.062216) (2.20000,2.004761) (2.40000,1.948070) (2.60000,1.892132) (2.80000,1.836937) (3.00000,1.782474) (3.20000,1.728733) (3.40000,1.675705) (3.60000,1.623379) (3.80000,1.571746) (4.00000,1.520796) (4.20000,1.470520) (4.40000,1.420909) (4.60000,1.371953) (4.80000,1.323645) (5.00000,1.275974) (5.20000,1.228932) (5.40000,1.182511) (5.60000,1.136703) (5.80000,1.091498) (6.00000,1.046889) (6.20000,1.002868) (6.40000,0.959427) (6.60000,0.916559) (6.80000,0.874254) (7.00000,0.832506) (7.20000,0.791308) (7.40000,0.750652) (7.60000,0.710531) (7.80000,0.670937) (8.00000,0.631864) (8.20000,0.593305) (8.40000,0.555252) (8.60000,0.517700) (8.80000,0.480642) (9.00000,0.444070) (9.20000,0.407980) (9.40000,0.372363) (9.60000,0.337215) (9.80000,0.302528) (10.00000,0.268298) (10.20000,0.234517) (10.40000,0.201180) (10.60000,0.168281) (10.80000,0.135815) (11.00000,0.103776) (11.20000,0.072158) (11.40000,0.040956) (11.60000,0.010164) (11.80000,-0.020223) (12.00000,-0.050210)};
\fill[sea] (4.40414,0) circle(2pt);
\node[anchor=east,sea] at (11.87,2.53) {$s_*$ \quad binding peak};
\node[anchor=east,ink] at (11.87,2.07) {$s_{\rm c}$ \quad critical};
\node[anchor=east,rust] at (11.87,1.61) {$0.15$ \quad estimate};
\end{tikzpicture}
\end{center}
{\small\color{muted}Figure 2. The right side of \eqref{speed} divided by $(\rho-1)^2$, as a function of $\rho$, with its continuous value $C(s)$ at $1$. Motion is forbidden where the curve is negative. At the peak the inner end of the forbidden interval is near $0.95505$.\par}

\medskip
\noindent\textbf{Rational enclosures.} At $s_*$ the zero lies in $(0.9550517,0.9550519)$. To check signs let $I_k=\int_b^1w^k\dd x$. Integration of $(xw^k)'$ gives $(2k-1)I_k=b\,w(b)^k-kI_{k-1}$ for $k\ge1$. Expand \eqref{J} through degree $48$ in $(\rho^{-2}-1)w$. With $\kappa=|\rho^{-2}-1|\,w(b)<1$ the tail is at most $(1-b)\big|\binom{1/2}{48}\big|\kappa^{49}/(1-\kappa)$. For Corollary~\ref{spread} the same expansion at $\rho=0.97$ is combined with interval bounds for $J^2/[2(J-M)]$. For $P_{\min}$ put $\R=1$, $A=(H^{-2}-1)/2$ and $\gamma=1-1/A$. Then $J_H=\sqrt A\int_b^1\sqrt{1-\gamma x^2}\,\dd x/x$. After degree $54$ in $\gamma x^2$ the integrated binomial remainder is at most $\gamma^{55}/[110(1-\gamma)]$ before multiplication by $\sqrt A$. Logarithms use the first $32$ odd powers in $\log y=2\operatorname{arctanh}\frac{y-1}{y+1}$. All computations use the enclosure of $q_*$ from Proposition~\ref{peak}. The accompanying archive contains the exact arithmetic.

\section*{Formal verification}
The proof files are available at \url{https://doi.org/10.5281/zenodo.25694080}. See \nolinkurl{Verification.md} for the scope of each result and \nolinkurl{Inspect.lean} for the theorem statements. Lean~4 verifies the numerical disproof from the printed formula, including ordinary rounding, the corrected entries and Proposition~\ref{peak}. In \nolinkurl{Transcendence.lean}, \texttt{E39.Peak.exact\_pair} proves the root characterization and transcendence. The declaration \texttt{E39.table\_and\_threshold} includes the comparison with $0.15$. \texttt{E39.GPR.same\_peak} verifies the shared maximizer in the two normalizations. Theorem~\ref{shell} is checked for the shell equation. For Theorem~\ref{trap} and Remark~\ref{better}, \texttt{E39.Radial.universal\_exterior} and \texttt{tail\_exterior} prove the conditional implications from moment and balance hypotheses to negative expansion signs. The constants and the scalar estimates of the two-population construction are checked separately. The gas results have no end-to-end formal proof. The field equations, exterior existence, moving-domain transport, smooth data constructions and geometric interpretation remain outside Lean. The appendix enclosures use separate rational arithmetic.
\section*{Use of AI tools}
This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work, Lean formalization and drafting text. The author directed the research.

\end{document}